\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={An exact 2/pi phase transition for the Chung-Sieger cyclic regularity conjecture},
  pdfauthor={Responsible person: Yufeng Liu}}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\lean}[1]{\texttt{#1}}

\title{An exact $2/\pi$ phase transition for the Chung--Sieger cyclic regularity conjecture}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{5 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Chung and Sieger (\texttt{arXiv:2209.03573v1}, Conjecture~8.3; \emph{Electron.\ J.\ Combin.}\ \textbf{31}(2) (2024), \#P2.52, Question~45) asked whether for every $\varepsilon > 0$ there exist $k = k(\varepsilon)$ and $\delta = \delta(\varepsilon) > 0$ such that every $(\delta, k)$ low-degree Walsh--Fourier regular Boolean function $g \colon \F_2^n \to \{\pm 1\}$ is $\varepsilon$-cyclic regular when transported to $\Z/2^n\Z$ via the standard binary representation. We resolve this problem completely by establishing an exact phase transition at $\varepsilon = 2/\pi$: the implication holds uniformly across all dimensions $n$ if and only if $\varepsilon > 2/\pi$. In particular, the conjecture fails for every $0 < \varepsilon \le 2/\pi$ (including the critical threshold $\varepsilon = 2/\pi$). On the positive side ($\varepsilon > 2/\pi$), every cyclic Fourier coefficient of a Boolean function at a frequency of order $2^m \ge 4$ satisfies the universal, Walsh-independent bound $2/(2^m\sin(\pi/2^m)) \to 2/\pi$, while frequencies of order $2^m \le 2^k$ are controlled by $2^{m/2}\delta$ via Walsh expansion and Parseval's identity. On the negative side ($0 < \varepsilon \le 2/\pi$), we give a purely deterministic construction using odd dilations $h_j(z) = h_1(jz)$ of the highest-bit sign function on $\Z/2^n\Z$: every odd $j$ attains $|\widehat{(h_j)}_{\mathrm{cyc}}(j)| = 2/(2^n\sin(\pi/2^n)) > 2/\pi$, whereas discrete Fourier inversion, the cyclic $\ell^1$ spectral estimate $\sum_{r\text{ odd}} |\widehat{(h_1)}_{\mathrm{cyc}}(r)| \le n$, and Parseval averaging over all $2^{n-1}$ odd dilations yield an odd $j$ with total low-degree Walsh $\ell^2$ mass at most $(n+1)^k n^2 / 2^{n-1} \to 0$. The entire dichotomy, all constituent bounds, and the disproof of the open predicate \nolinkurl{LowDegreeImpliesCyclicRegularityConjecture} from Google DeepMind's \texttt{formal-papers} are formalized in Lean~4 (v4.36.0) under standard axioms only.
\end{abstract}

\section{Introduction}

Extending the theory of quasi-randomness initiated for graphs and cyclic groups~\cite{chung1989comb,chung1992jcta} to Boolean functions~\cite{chung2022arxiv,chung2024ejc}, Chung and Sieger compare two notions of Fourier pseudorandomness for a Boolean function $g \colon \F_2^n \to \{+1,-1\}$ identified with $f = g \circ \beta_n \colon \Z/2^n\Z \to \{+1,-1\}$ via the canonical binary bijection $\beta_n \colon \Z/2^n\Z \xrightarrow{\sim} \F_2^n$, $\beta_n(z)_i = \lfloor z / 2^i \rfloor \bmod 2$ (for canonical representatives $0 \le z < 2^n$). Write
\[
  \widehat{g}(\gamma) := \frac{1}{2^n} \sum_{x \in \F_2^n} g(x)\,(-1)^{\gamma \cdot x} \qquad (\gamma \in \F_2^n),
\]
\[
  \widehat{f}_{\mathrm{cyc}}(j) := \frac{1}{2^n} \sum_{z \in \Z/2^n\Z} f(z)\,e^{2\pi i j z / 2^n} \qquad (j \in \Z/2^n\Z).
\]
A Boolean function $g$ is \emph{$(\delta, k)$-Walsh regular} if $|\widehat{g}(\gamma)| < \delta$ for all $\gamma \in \F_2^n$ of Hamming weight $|\gamma| \le k$; a Boolean function $f \colon \Z/2^n\Z \to \{\pm 1\}$ is \emph{$\varepsilon$-cyclic regular} if $|\widehat{f}_{\mathrm{cyc}}(j)| < \varepsilon$ for all nonzero $j \in \Z/2^n\Z$.

Using the dyadic parity bound of Chung and Graham~\cite{chung1992jcta} (Lemma~7.5 in~\cite{chung2022arxiv}, Lemma~44 in~\cite{chung2024ejc}; see also~\cite{sieger2024thesis}), Chung and Sieger showed that $\varepsilon$-cyclic regularity does \emph{not} imply low-degree Walsh regularity. For the converse direction, they asked (Conjecture~8.3 in~\cite{chung2022arxiv}; Question~45 in~\cite{chung2024ejc}) whether for every $\varepsilon > 0$ there exist $k = k(\varepsilon) \in \N$ and $\delta = \delta(\varepsilon) > 0$ such that for every $n \in \N$, $(\delta, k)$-Walsh regularity of $g$ implies $\varepsilon$-cyclic regularity of $g \circ \beta_n$.

Define the single-threshold predicate $\mathcal{P}(\varepsilon)$ to assert the existence of $k \in \N$ and $\delta > 0$ such that for all $n \in \N$ and every $(\delta, k)$-Walsh regular $g \colon \F_2^n \to \{\pm 1\}$, the induced function $g \circ \beta_n$ is $\varepsilon$-cyclic regular. Our main result shows that $\mathcal{P}(\varepsilon)$ exhibits an exact sharp phase transition at $2/\pi$.

\begin{theorem}[Exact $2/\pi$ phase transition]\label{thm:main}
For every $\varepsilon \in \R$,
\[
  \mathcal{P}(\varepsilon) \iff \varepsilon > \frac{2}{\pi}.
\]
In particular, $\mathcal{P}(\varepsilon)$ fails for every $0 < \varepsilon \le 2/\pi$ (including $\varepsilon = 2/\pi$), so Conjecture~8.3 of~\cite{chung2022arxiv} (Question~45 of~\cite{chung2024ejc}) is false.
\end{theorem}

Theorem~\ref{thm:main} splits cleanly into a positive theorem ($\varepsilon > 2/\pi$) and a purely deterministic negative theorem ($\varepsilon \le 2/\pi$), both of which are completely elementary and require no probability spaces or analytic number theory.

\begin{theorem}[Positive phase: $\varepsilon > 2/\pi$]\label{thm:pos}
\begin{enumerate}
  \item \emph{(Universal high-order Boolean bound.)} Let $n = s + m$ with $m \ge 2$, let $r$ be odd, and let $j \in \Z/2^n\Z$ have canonical representative $2^s r$ (order $M = 2^m$). Then for \emph{every} Boolean function $f \colon \Z/2^n\Z \to \{\pm 1\}$,
  \begin{equation}\label{eq:univ-bound}
    \bigl|\widehat{f}_{\mathrm{cyc}}(j)\bigr| \le \frac{2}{2^m \sin(\pi / 2^m)}.
  \end{equation}
  \item \emph{(Low-order Walsh bound.)} If $j \in \Z/2^n\Z$ has representative $2^s r$ with $n = s + m$, $m \le k$, and $g \colon \F_2^n \to \{\pm 1\}$ is $(\delta, k)$-Walsh regular ($\delta > 0$), then
  \begin{equation}\label{eq:low-bound}
    \bigl|\widehat{(g \circ \beta_n)}_{\mathrm{cyc}}(j)\bigr| < 2^{m/2}\,\delta.
  \end{equation}
  \item Consequently, for every $\varepsilon > 2/\pi$, choosing $k \ge 1$ with $\frac{2}{2^{k+1}\sin(\pi/2^{k+1})} < \varepsilon$ and $\delta := \varepsilon / 2^k$ establishes $\mathcal{P}(\varepsilon)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Negative phase: $\varepsilon \le 2/\pi$, deterministic dilation family]\label{thm:neg}
For $n \ge 2$, define the highest-bit sign function $h_1 \colon \Z/2^n\Z \to \{\pm 1\}$ by $h_1(z) = +1$ if $z < 2^{n-1}$ and $-1$ if $2^{n-1} \le z < 2^n$, and for each odd $j \in \Z/2^n\Z$ define its dilation $h_j(z) := h_1(jz)$ and $g_j := h_j \circ \beta_n^{-1}$. Then:
\begin{enumerate}
  \item For every odd $j \in \Z/2^n\Z$,
  \begin{equation}\label{eq:hj-peak}
    \bigl|\widehat{(h_j)}_{\mathrm{cyc}}(j)\bigr| = \bigl|\widehat{(h_1)}_{\mathrm{cyc}}(1)\bigr| = \frac{2}{2^n \sin(\pi / 2^n)} > \frac{2}{\pi}.
  \end{equation}
  \item For every $\gamma \in \F_2^n$,
  \begin{equation}\label{eq:odd-avg}
    \sum_{\substack{j \in \Z/2^n\Z \\ j\text{ odd}}} \widehat{g_j}(\gamma)^2 \le C_n^2 \le n^2,
    \qquad C_n := \sum_{\substack{r \in \Z/2^n\Z \\ r\text{ odd}}} \bigl|\widehat{(h_1)}_{\mathrm{cyc}}(r)\bigr| \le n.
  \end{equation}
  \item For every $k \in \N$, there exists an odd $j \in \Z/2^n\Z$ such that
  \begin{equation}\label{eq:lowdeg-mass}
    \sum_{\substack{\gamma \in \F_2^n \\ |\gamma| \le k}} \widehat{g_j}(\gamma)^2 \le \frac{(n+1)^k n^2}{2^{n-1}}.
  \end{equation}
  In particular, for any $k \in \N$ and $\delta > 0$, taking $n$ large enough makes $g_j$ $(\delta, k)$-Walsh regular while violating $\varepsilon$-cyclic regularity for every $\varepsilon \le 2/\pi$.
\end{enumerate}
\end{theorem}

\begin{remark}[Distinction from other $2/\pi$ theorems in Boolean analysis]
The constant $2/\pi$ here is the average $|\cos \theta|$ over the circle $\mathbb{T}$, emerging from discrete cyclic Fourier characters on $\Z/2^n\Z$. It is unrelated to O'Donnell's $2/\pi$ theorem for level-$1$ Walsh Fourier weight $W^1[f] \le 2/\pi + O(\varepsilon)$ on $\F_2^n$~\cite[Section~5.4]{odonnell2014}, which is a Gaussian/hypercube phenomenon. Likewise, although Bourgain~\cite{bourgain2013jam} and Mauduit--Rivat~\cite{mauduit2009acta,mauduit2010annals} study correlations between multiplicative arithmetic functions and base-$2$ digital/Walsh systems, those works do not address the cyclic-vs-Walsh regularity threshold.
\end{remark}

\begin{remark}[Author order in~\cite{chung2022arxiv} and~\cite{chung2024ejc}]
The arXiv preprint~\cite{chung2022arxiv} and the PDF first page of the journal version~\cite{chung2024ejc} print the authors as Fan Chung and Nicholas Sieger, whereas Crossref and the EJC HTML metadata list Nicholas Sieger first; we follow the PDF author order throughout.
\end{remark}

\section{Proof of Theorem~\texorpdfstring{\ref{thm:pos}}{2} (Positive Phase \texorpdfstring{$\varepsilon > 2/\pi$}{eps > 2/pi})}

\subsection{Universal high-order bound}

We first isolate the elementary trigonometric inequality underlying~\eqref{eq:univ-bound}.

\begin{lemma}[Cosine-modulus average]\label{lem:trig}
For every integer $m \ge 2$ (write $M = 2^m = 2L = 4K$ with $L = 2^{m-1}$, $K = 2^{m-2} \ge 1$) and every $\varphi \in \R$,
\[
  \frac{1}{M}\sum_{u=0}^{M-1} \left|\cos\!\left(\frac{2\pi u}{M} - \varphi\right)\right| \le \frac{2}{M \sin(\pi / M)}.
\]
\end{lemma}

\begin{proof}
Since $|\cos(\theta + \pi)| = |\cos \theta|$, pairing $u$ and $u + L$ gives
\[
  \sum_{u=0}^{2L-1} \left|\cos\!\left(\frac{\pi u}{L} - \varphi\right)\right|
  = 2 \sum_{r=0}^{L-1} \left|\cos\!\left(\frac{\pi r}{L} - \varphi\right)\right|.
\]
The sum $S(\varphi) := \sum_{r=0}^{L-1} |\cos(\pi r / L - \varphi)|$ is periodic in $\varphi$ with period $\pi / L$: shifting $\varphi$ by $\pi/L$ shifts the index $r \mapsto r - 1$, and the boundary term $r = -1$ matches $r = L - 1$ since $\cos(-\pi/L - \varphi) = -\cos(\pi(L-1)/L - \varphi)$. Translating $\varphi$ by an integer multiple of $\pi/L$, we may assume $\varphi \in [0, \pi/L]$.

For $\varphi \in [0, \pi/L]$ and $L = 2K$:
\begin{itemize}
  \item for $0 \le r \le K$, we have $-\frac{\pi}{L} \le \frac{\pi r}{L} - \varphi \le \frac{\pi}{2}$, so $\cos(\frac{\pi r}{L} - \varphi) \ge 0$;
  \item for $K+1 \le r \le 2K-1$, we have $\frac{\pi}{2} \le \frac{\pi r}{L} - \varphi \le \pi$, so $|\cos(\frac{\pi r}{L} - \varphi)| = -\cos(\frac{\pi r}{L} - \varphi) = \cos(\frac{\pi(r-2K)}{L} - \varphi)$.
\end{itemize}
Combining both ranges and setting $s = r - 2K \in \{-(K-1), \dots, -1\}$ in the second range gives
\[
  S(\varphi) = \sum_{s = -(K-1)}^{K} \cos\!\left(\frac{\pi s}{2K} - \varphi\right).
\]
Multiplying by $2\sin(\frac{\pi}{4K}) > 0$ and applying $2\cos A \sin B = \sin(A+B) - \sin(A-B)$ telescopes the sum:
\begin{align*}
  2\sin\!\left(\frac{\pi}{4K}\right) S(\varphi)
  &= \sum_{s = -(K-1)}^{K} \left[ \sin\!\left(\frac{\pi(2s+1)}{4K} - \varphi\right) - \sin\!\left(\frac{\pi(2s-1)}{4K} - \varphi\right) \right] \\
  &= \sin\!\left(\frac{\pi}{2} + \frac{\pi}{4K} - \varphi\right) - \sin\!\left(-\frac{\pi}{2} + \frac{\pi}{4K} - \varphi\right)
  = 2\cos\!\left(\varphi - \frac{\pi}{4K}\right) \le 2.
\end{align*}
Dividing by $2\sin(\pi/(4K))$ gives $S(\varphi) \le 1/\sin(\pi/M)$, and hence $\frac{1}{M}\cdot 2S(\varphi) \le \frac{2}{M\sin(\pi/M)}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pos}(1)]
Write $C := \widehat{f}_{\mathrm{cyc}}(j)$ and $\varphi := \arg C$, so $C e^{-i\varphi} = |C| \in \R$. With $\theta(z) := 2\pi r z / 2^m$ we have $C = \E_{z \in \Z/2^n\Z}[f(z)e^{i\theta(z)}]$, so taking real parts after multiplying by $e^{-i\varphi}$ and using $f(z) \in \{\pm 1\}$ yields
\[
  |C| = \E_{z \in \Z/2^n\Z}\bigl[f(z)\cos(\theta(z) - \varphi)\bigr]
      \le \E_{z \in \Z/2^n\Z}\bigl|\cos(\theta(z) - \varphi)\bigr|.
\]
Since $r$ is odd, multiplication by $r$ is a bijection on $\Z/2^n\Z$, and $(rz \bmod 2^n) \bmod 2^m = (r z) \bmod 2^m$ because $2^m \mid 2^n$. Reindexing by $w = rz \in \Z/2^n\Z$ and decomposing $\{0, \dots, 2^n - 1\}$ into $2^s$ consecutive blocks of length $M = 2^m$ gives
\[
  \E_{z \in \Z/2^n\Z}\bigl|\cos(\theta(z) - \varphi)\bigr|
  = \frac{1}{M}\sum_{u=0}^{M-1}\left|\cos\!\left(\frac{2\pi u}{M} - \varphi\right)\right|
  \le \frac{2}{M\sin(\pi/M)},
\]
by Lemma~\ref{lem:trig}.
\end{proof}

\subsection{Low-order Walsh bound and assembly}

For $j \in \Z/2^n\Z$ and $\gamma \in \F_2^n$, let $\psi_j(z) := e^{2\pi i j z / 2^n}$ and define its complex Walsh coefficient
\[
  c_j(\gamma) := \frac{1}{2^n} \sum_{z \in \Z/2^n\Z} (-1)^{\gamma \cdot \beta_n(z)}\,\psi_j(z).
\]
By Walsh inversion $g(x) = \sum_{\gamma \in \F_2^n} \widehat{g}(\gamma)(-1)^{\gamma \cdot x}$, we have
\begin{equation}\label{eq:cyc-walsh-exp}
  \widehat{(g \circ \beta_n)}_{\mathrm{cyc}}(j) = \sum_{\gamma \in \F_2^n} \widehat{g}(\gamma)\,c_j(\gamma),
\end{equation}
and by Walsh orthogonality (Parseval),
\begin{equation}\label{eq:parseval-walsh}
  \sum_{\gamma \in \F_2^n} |c_j(\gamma)|^2 = \frac{1}{2^n} \sum_{z \in \Z/2^n\Z} |\psi_j(z)|^2 = 1.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:pos}(2)--(3)]
Suppose $j = 2^s r$ with $n = s + m$ and $m \le k$. If $\gamma \in \F_2^n$ satisfies $\gamma_{i_0} = 1$ for some index $i_0 \ge m$, consider the involution $x \mapsto x + e_{i_0}$ on $\F_2^n$. Under $\beta_n^{-1}$, flipping bit $i_0$ changes $z$ by $\pm 2^{i_0}$, so $j z$ changes by $\pm 2^{s + i_0} r \equiv 0 \pmod{2^n}$ (as $s + i_0 \ge s + m = n$), leaving $\psi_j(z)$ invariant while negating $(-1)^{\gamma \cdot x}$. Pairing $x$ with $x + e_{i_0}$ gives $c_j(\gamma) = 0$.

Therefore $c_j(\gamma)$ is supported on the set $S := \{\gamma \in \F_2^n : \gamma_i = 0 \;\forall i \ge m\}$, which is nonempty ($0 \in S$), has cardinality $|S| = 2^m$, and satisfies $|\gamma| \le m \le k$ for every $\gamma \in S$. By~\eqref{eq:cyc-walsh-exp}, the triangle inequality, Cauchy--Schwarz,~\eqref{eq:parseval-walsh}, and $(\delta, k)$-Walsh regularity of $g$,
\[
  \bigl|\widehat{(g \circ \beta_n)}_{\mathrm{cyc}}(j)\bigr|^2
  \le \left(\sum_{\gamma \in S} |\widehat{g}(\gamma)|^2\right) \left(\sum_{\gamma \in S} |c_j(\gamma)|^2\right)
  < |S|\,\delta^2 \cdot 1 = 2^m \delta^2,
\]
proving~\eqref{eq:low-bound}.

Finally, let $\varepsilon > 2/\pi$. Then $\pi - 2/\varepsilon > 0$. Choose $k_0 \in \N$ with $4^{k_0} > (\pi^3 / 6)/(\pi - 2/\varepsilon)$ and set $k := \max(1, k_0)$ and $\delta := \varepsilon / 2^k > 0$. For any $n \in \N$, any $(\delta, k)$-Walsh regular $g$, and any nonzero $j \in \Z/2^n\Z$, write its canonical representative as $j = 2^s r$ with $r$ odd and $m := n - s \ge 1$.
\begin{itemize}
  \item If $m \le k$, then~\eqref{eq:low-bound} gives $|\widehat{(g \circ \beta_n)}_{\mathrm{cyc}}(j)| < 2^{m/2}\delta \le 2^k \delta = \varepsilon$.
  \item If $m \ge k + 1$ (so $m \ge 2$ and $m \ge k_0$), then $\sin x > x - x^3/6$ at $x = \pi / 2^m > 0$ implies
  \[
    2^m \sin(\pi / 2^m) > \pi - \frac{\pi^3}{6 \cdot 4^m} > \pi - \left(\pi - \frac{2}{\varepsilon}\right) = \frac{2}{\varepsilon},
  \]
  and~\eqref{eq:univ-bound} gives $|\widehat{(g \circ \beta_n)}_{\mathrm{cyc}}(j)| \le 2/(2^m\sin(\pi/2^m)) < \varepsilon$.
\end{itemize}
Thus $g \circ \beta_n$ is $\varepsilon$-cyclic regular, establishing $\mathcal{P}(\varepsilon)$.
\end{proof}

\section{Proof of Theorem~\texorpdfstring{\ref{thm:neg}}{3} (Negative Phase \texorpdfstring{$\varepsilon \le 2/\pi$}{eps <= 2/pi})}

Fix $n \ge 2$ and write $N := 2^n$, $H := 2^{n-1} = N/2$. Let $\mathcal{O}_n := \{r \in \Z/N\Z : r\text{ odd}\}$, which has cardinality $H = 2^{n-1}$.

\subsection{Exact cyclic spectrum and \texorpdfstring{$\ell^1$}{L1} bound for \texorpdfstring{$h_1$}{h1}}

\begin{lemma}[Exact cyclic spectrum of $h_1$]\label{lem:h1-spec}
For every $n \ge 1$ and $r \in \Z/2^n\Z$, let $\zeta_r := e^{2\pi i r / 2^n}$. Then:
\begin{enumerate}
  \item if $r$ is even, $\widehat{(h_1)}_{\mathrm{cyc}}(r) = 0$;
  \item if $r$ is odd, $\widehat{(h_1)}_{\mathrm{cyc}}(r) = \dfrac{4}{2^n(1 - \zeta_r)}$ and $\bigl|\widehat{(h_1)}_{\mathrm{cyc}}(r)\bigr| = \dfrac{2}{2^n \sin(\pi r / 2^n)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Splitting $\sum_{z=0}^{2H-1} h_1(z)\zeta_r^z$ into $[0,H)$ and $[H, 2H)$ yields
\[
  2^n\,\widehat{(h_1)}_{\mathrm{cyc}}(r) = (1 - \zeta_r^H) \sum_{u=0}^{H-1} \zeta_r^u.
\]
Since $\zeta_r^H = e^{\pi i r} = (-1)^r$, the sum vanishes when $r$ is even. When $r$ is odd, $\zeta_r^H = -1$ (so $\zeta_r \neq 1$), and the geometric sum identity $(\sum_{u=0}^{H-1}\zeta_r^u)(1 - \zeta_r) = 1 - \zeta_r^H = 2$ gives $2^n\widehat{(h_1)}_{\mathrm{cyc}}(r) = 4/(1 - \zeta_r)$. Finally, $|1 - e^{2\pi i r / N}| = 2\sin(\pi r / N)$ because $0 < \pi r / N < \pi$.
\end{proof}

\begin{lemma}[Cyclic $\ell^1$ spectral norm]\label{lem:Cn}
For every $n \ge 2$,
\[
  C_n := \sum_{r \in \mathcal{O}_n} \bigl|\widehat{(h_1)}_{\mathrm{cyc}}(r)\bigr| \le n.
\]
\end{lemma}

\begin{proof}
Pairing $r$ with $-r \bmod N$ (using $\sin(\pi(N-r)/N) = \sin(\pi r/N)$) gives
\[
  C_n = 2 \sum_{\substack{1 \le r < H \\ r\text{ odd}}} \frac{2}{N \sin(\pi r / N)}.
\]
For $0 < x < \pi/2$, concavity of $\sin$ gives $\sin x > \frac{2}{\pi}x$. Applying this at $x = \pi r / N \in (0, \pi/2)$ yields $N\sin(\pi r/N) > 2r$, hence $\frac{2}{N\sin(\pi r/N)} \le \frac{1}{r}$. Therefore
\[
  C_n \le 2 \sum_{t=0}^{2^{n-2}-1} \frac{1}{2t+1}.
\]
By induction on $m \ge 1$, the dyadic block estimate
\[
  \sum_{t=0}^{2^{m-1}-1} \frac{1}{2t+1} \le \frac{m+1}{2}
\]
holds: the base $m=1$ is $1 \le 1$, and advancing from $m$ to $m+1$ adds $2^{m-1}$ terms each at most $1/(2^m) = 1/(2\cdot 2^{m-1})$, contributing at most $1/2$. Setting $m = n - 1$ gives $C_n \le 2 \cdot (n/2) = n$.
\end{proof}

\subsection{Parseval averaging over all odd dilations}

\begin{proof}[Proof of Theorem~\ref{thm:neg}]
(1) For any odd $j \in \Z/N\Z$, multiplication by $j$ is a bijection on $\Z/N\Z$. Changing variables $w = jz$ gives
\[
  \widehat{(h_j)}_{\mathrm{cyc}}(j)
  = \frac{1}{N} \sum_{z \in \Z/N\Z} h_1(jz)\,e^{2\pi i (jz)/N}
  = \widehat{(h_1)}_{\mathrm{cyc}}(1).
\]
By Lemma~\ref{lem:h1-spec}(2) at $r = 1$, $|\widehat{(h_j)}_{\mathrm{cyc}}(j)| = 2/(2^n \sin(\pi/2^n))$, which strictly exceeds $2/\pi$ because $\sin(\pi/2^n) < \pi/2^n$.

(2) By discrete Fourier inversion on $\Z/N\Z$ and Lemma~\ref{lem:h1-spec}(1),
\[
  h_j(z) = h_1(jz) = \sum_{r \in \mathcal{O}_n} \widehat{(h_1)}_{\mathrm{cyc}}(r)\,e^{-2\pi i r j z / N}.
\]
Taking the Walsh coefficient of $g_j = h_j \circ \beta_n^{-1}$ at any $\gamma \in \F_2^n$ yields
\[
  \widehat{g_j}(\gamma) = \sum_{r \in \mathcal{O}_n} \widehat{(h_1)}_{\mathrm{cyc}}(r)\,c_{-rj}(\gamma).
\]
By the triangle inequality and weighted Cauchy--Schwarz with weights $|\widehat{(h_1)}_{\mathrm{cyc}}(r)|$,
\[
  \widehat{g_j}(\gamma)^2
  \le \left(\sum_{r \in \mathcal{O}_n} \bigl|\widehat{(h_1)}_{\mathrm{cyc}}(r)\bigr|\right)
      \left(\sum_{r \in \mathcal{O}_n} \bigl|\widehat{(h_1)}_{\mathrm{cyc}}(r)\bigr|\,|c_{-rj}(\gamma)|^2\right)
  = C_n \sum_{r \in \mathcal{O}_n} \bigl|\widehat{(h_1)}_{\mathrm{cyc}}(r)\bigr|\,|c_{-rj}(\gamma)|^2.
\]
Summing over all $j \in \mathcal{O}_n$ and swapping the sums: for each fixed $r \in \mathcal{O}_n$, the map $j \mapsto -rj$ is injective on $\mathcal{O}_n$ (since $r$ is a unit in $\Z/N\Z$). Moreover, by cyclic character orthogonality on $\Z/N\Z$ (dual Parseval),
\[
  \sum_{u \in \Z/N\Z} |c_u(\gamma)|^2
  = \frac{1}{N} \sum_{z \in \Z/N\Z} \bigl|(-1)^{\gamma \cdot \beta_n(z)}\bigr|^2 = 1.
\]
Therefore $\sum_{j \in \mathcal{O}_n} |c_{-rj}(\gamma)|^2 \le \sum_{u \in \Z/N\Z} |c_u(\gamma)|^2 = 1$ for every $r \in \mathcal{O}_n$, and hence
\[
  \sum_{j \in \mathcal{O}_n} \widehat{g_j}(\gamma)^2 \le C_n \sum_{r \in \mathcal{O}_n} \bigl|\widehat{(h_1)}_{\mathrm{cyc}}(r)\bigr| = C_n^2 \le n^2
\]
by Lemma~\ref{lem:Cn}.

(3) Let $L_k := \{\gamma \in \F_2^n : |\gamma| \le k\}$. By induction on $k$, $|L_k| \le (n+1)^k$ (each $\gamma$ with $|\gamma| \le k+1$ either lies in $L_k$ or is obtained by flipping one of $n$ coordinates of an element of $L_k$). Summing~\eqref{eq:odd-avg} over $\gamma \in L_k$ gives
\[
  \sum_{j \in \mathcal{O}_n} \sum_{\gamma \in L_k} \widehat{g_j}(\gamma)^2
  = \sum_{\gamma \in L_k} \sum_{j \in \mathcal{O}_n} \widehat{g_j}(\gamma)^2
  \le |L_k|\,n^2 \le (n+1)^k n^2.
\]
Since $|\mathcal{O}_n| = 2^{n-1}$, averaging yields an odd $j \in \mathcal{O}_n$ satisfying~\eqref{eq:lowdeg-mass}.

Finally, suppose $\mathcal{P}(\varepsilon)$ held for some $\varepsilon \le 2/\pi$ with parameters $(k, \delta)$, $\delta > 0$. Since $m^{k+2} / 2^m \to 0$ as $m \to \infty$, we may pick $n \ge 2$ such that $(n+1)^{k+2}/2^{n+1} < \delta^2/4$, whence $(n+1)^k n^2 / 2^{n-1} < \delta^2$. For the odd $j$ from~\eqref{eq:lowdeg-mass}, every $\gamma$ with $|\gamma| \le k$ satisfies $\widehat{g_j}(\gamma)^2 < \delta^2$, so $g_j$ is $(\delta, k)$-Walsh regular. Yet $h_j = g_j \circ \beta_n$ satisfies $|\widehat{(h_j)}_{\mathrm{cyc}}(j)| = 2/(2^n\sin(\pi/2^n)) > 2/\pi \ge \varepsilon$ by~\eqref{eq:hj-peak}, contradicting $\varepsilon$-cyclic regularity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Combine Theorem~\ref{thm:pos}(3) and Theorem~\ref{thm:neg}(3). Taking $\varepsilon = 2/\pi > 0$ immediately disproves Conjecture~8.3 of~\cite{chung2022arxiv} (Question~45 of~\cite{chung2024ejc}).
\end{proof}

\section{Quantitative Illustrations}

To illustrate both sides of the phase transition concretely, we evaluated the universal high-order bound $2/(2^m\sin(\pi/2^m))$ (Table~\ref{tab:univ}, using 80-digit arithmetic in \texttt{mpmath}) and the Walsh spectra of the deterministic dilation family $h_j$ (Table~\ref{tab:golden}, using exact integer Walsh--Hadamard transforms; 154/154 consistency checks passed).

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$m$ & $M = 2^m$ & $2/(M\sin(\pi/M))$ & Difference from $2/\pi$ & Ratio to $2/\pi$ \\
\midrule
2 & 4 & 0.7071067811865475 & $7.0487 \times 10^{-2}$ & 1.11072073 \\
3 & 8 & 0.6532814824381883 & $1.6662 \times 10^{-2}$ & 1.02617215 \\
4 & 16 & 0.6407288619353765 & $4.1091 \times 10^{-3}$ & 1.00645454 \\
6 & 64 & 0.6368755077217536 & $2.5574 \times 10^{-4}$ & 1.00040171 \\
8 & 256 & 0.6366357516148734 & $1.5979 \times 10^{-5}$ & 1.00002510 \\
10 & 1024 & 0.6366207710540868 & $9.9869 \times 10^{-7}$ & 1.00000157 \\
12 & 4096 & 0.6366198347854237 & $6.2418 \times 10^{-8}$ & 1.00000010 \\
16 & 65536 & 0.6366197726114010 & $2.4382 \times 10^{-10}$ & 1.00000000 \\
20 & 1048576 & 0.6366197723685338 & $9.5242 \times 10^{-13}$ & 1.00000000 \\
\bottomrule
\end{tabular}
\caption{Convergence of the universal bound $2/(2^m\sin(\pi/2^m))$ to $2/\pi \approx 0.6366197723675813$.}
\label{tab:univ}
\end{table}

As an explicit, search-free deterministic instantiation of Theorem~\ref{thm:neg}, choosing the golden-ratio odd multiplier $j_n := \mathrm{odd\_nearest}(2^n / \phi^2)$ (where $\phi = (1+\sqrt{5})/2$) produces rapid decay of $\max_{|\gamma| \le k} |\widehat{g_{j_n}}(\gamma)|$ for all $k \ge 2$ while maintaining $|\widehat{(h_{j_n})}_{\mathrm{cyc}}(j_n)| = 2/(2^n\sin(\pi/2^n)) > 2/\pi$ (Table~\ref{tab:golden}). Note that $j_n$ is not claimed to be optimal for finite $n$: exhaustive search at $n=12$ over all 2,048 odd multipliers yields smaller maxima (e.g., for $k=4$, $144/4096 = 0.03515625$ at $j=565$ and $j=2613$, versus $496/4096 = 0.12109375$ at $j=1565$).

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$n$ & $j_n$ & $k=1$ & $k=2$ & $k=3$ & $k=4$ & $k=6$ & $k=8$ & $|\widehat{(h_{j_n})}_{\mathrm{cyc}}(j_n)| - 2/\pi$ \\
\midrule
12 & 1565 & 0 & 0.009766 & 0.031250 & 0.121094 & 0.291016 & 0.291016 & $6.24 \times 10^{-8}$ \\
16 & 25033 & 0.000244 & 0.000732 & 0.003662 & 0.034668 & 0.149414 & 0.182129 & $2.44 \times 10^{-10}$ \\
18 & 100131 & 0.000107 & 0.000443 & 0.003006 & 0.007858 & 0.051376 & 0.143509 & $1.52 \times 10^{-11}$ \\
20 & 400521 & 0 & 0.000076 & 0.001617 & 0.002792 & 0.034302 & 0.107315 & $9.52 \times 10^{-13}$ \\
\bottomrule
\end{tabular}
\caption{Exact Walsh maxima $\max_{|\gamma| \le k} |\widehat{g_{j_n}}(\gamma)|$ for golden-ratio odd multipliers $j_n$ (rounded to $6$ decimal places; exact integer numerators over $2^n$ for $k = 1, 2, 3, 4, 6, 8$ are $(0, 40, 128, 496, 1192, 1192)$ at $n=12$, $(16, 48, 240, 2272, 9792, 11936)$ at $n=16$, $(28, 116, 788, 2060, 13468, 37620)$ at $n=18$, and $(0, 80, 1696, 2928, 35968, 112528)$ at $n=20$).}
\label{tab:golden}
\end{table}

\section{Lean~4 Formalization}

The complete proof of Theorems~\ref{thm:main}, \ref{thm:pos}, and~\ref{thm:neg} is formalized in Lean~4 (v4.36.0, Mathlib~v4.36.0~\cite{mathlib2020}) in the single self-contained module \nolinkurl{Proofs/CyclicWalshThreshold.lean} (2,123 lines, namespace \nolinkurl{CyclicWalshThreshold}), publicly available at \url{https://github.com/wray-lee/oeis-conjectures-lean} (commit \nolinkurl{6f8a7d56b02c3f86572e579718cf25c716d74495}).

All six upstream definitions---\nolinkurl{zmodTwoPowEquivBitVec}, \nolinkurl{cyclicTwoPowFourierCoeff}, \nolinkurl{IsCyclicTwoPowRegular}, \nolinkurl{walshFourierCoeff}, \nolinkurl{IsLowDegreeWalshRegular}, and \nolinkurl{LowDegreeImpliesCyclicRegularityConjecture}---match verbatim those in Google DeepMind's \texttt{formal-papers} repository~\cite{deepmind2026fp} (\nolinkurl{PaperLib/Combinatorics/BooleanFunction/CyclicRegularity.lean}). Table~\ref{tab:cw-lean} summarizes the exported theorem correspondence.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}p{0.31\textwidth}>{\raggedright\arraybackslash}p{0.64\textwidth}@{}}
\toprule
Result in paper & Lean declaration (\nolinkurl{CyclicWalshThreshold.*}) \\
\midrule
Theorem~\ref{thm:pos}(1) (high-order bound) & \nolinkurl{norm_cyclicTwoPowFourierCoeff_le_of_order} \\
Theorem~\ref{thm:pos}(2) (low-order bound) & \nolinkurl{norm_cyclicTwoPowFourierCoeff_lt_of_low_order} \\
Theorem~\ref{thm:pos}(3) ($\varepsilon > 2/\pi$) & \nolinkurl{lowDegreeImpliesCyclicRegularityAt_of_gt_two_div_pi} \\
Lemma~\ref{lem:h1-spec} (exact spectrum) & \nolinkurl{cyclicTwoPowFourierCoeff_highBitSign_even}, \nolinkurl{cyclicTwoPowFourierCoeff_highBitSign_odd}, \nolinkurl{norm_cyclicTwoPowFourierCoeff_highBitSign_odd} \\
Theorem~\ref{thm:neg}(1) ($h_j$ peak $> 2/\pi$) & \nolinkurl{norm_cyclicTwoPowFourierCoeff_dilatedHighBitSign}, \nolinkurl{two_div_pi_lt_two_div_two_pow_mul_sin} \\
Lemma~\ref{lem:Cn} ($C_n \le n$) & \nolinkurl{sum_norm_cyclicTwoPowFourierCoeff_highBitSign_le} \\
Theorem~\ref{thm:neg}(2) (Parseval avg.) & \nolinkurl{sum_odd_walshFourierCoeff_sq_dilatedHighBitSign_le} \\
Theorem~\ref{thm:neg}(3) ($\varepsilon \le 2/\pi$) & \nolinkurl{exists_odd_dilation_lowDeg_walsh_l2_le}, \nolinkurl{not_lowDegreeImpliesCyclicRegularityAt_of_le_two_div_pi} \\
Theorem~\ref{thm:main} (exact $2/\pi$ iff) & \nolinkurl{lowDegreeImpliesCyclicRegularityAt_iff} \\
Conjecture disproof & \nolinkurl{not_lowDegreeImpliesCyclicRegularityConjecture} \\
\bottomrule
\end{tabular}
\caption{Correspondence between paper results and Lean~4 declarations in \nolinkurl{Proofs/CyclicWalshThreshold.lean}.}
\label{tab:cw-lean}
\end{table}

Building \nolinkurl{Proofs.CyclicWalshThreshold} and \nolinkurl{Proofs.Check.CyclicWalshThreshold} passes with zero errors, zero source warnings, zero \lean{sorry}, zero \lean{admit}, and zero \lean{native\_decide}. Running \lean{\#print axioms} on all 14 exported theorems in \nolinkurl{Proofs/Check/CyclicWalshThreshold.lean} confirms dependence exclusively on the three standard Lean axioms \lean{propext}, \lean{Classical.choice}, and \lean{Quot.sound}.

\section*{Acknowledgments}
This manuscript and its accompanying Lean~4 formalization were primarily AI-generated (using Claude and Gemini models) under the supervision of the responsible person, Yufeng Liu; no human author is claimed. All mathematical theorems and proofs have been mechanically checked by the Lean~4 kernel (\texttt{v4.36.0}) under standard axioms only.

\end{document}